\documentclass[11pt,a4paper,reqno]{amsart}
\PassOptionsToPackage{expansion=false}{microtype}
\usepackage[T1]{fontenc}
\usepackage{lmodern,amsmath,amssymb,mathtools,booktabs,microtype,xcolor}
\usepackage[width=151mm,height=231mm,headheight=14pt,headsep=8mm,footskip=11mm]{geometry}
\usepackage[unicode,bookmarksopen=true]{hyperref}
\definecolor{ink}{HTML}{163C54}
\definecolor{sea}{HTML}{006864}
\hypersetup{colorlinks=true,linkcolor=ink,citecolor=sea,urlcolor=sea,
pdfauthor={Rui Hao},pdfsubject={Complex Geometry of Integers}}
\numberwithin{equation}{section}
\newtheorem{thm}{Theorem}[section]
\newtheorem{prop}[thm]{Proposition}

\theoremstyle{remark}

\newcommand{\F}{\mathbb F}
\newcommand{\Q}{\mathbb Q}
\newcommand{\C}{\mathbb C}
\newcommand{\Z}{\mathbb Z}

\newcommand{\ii}{\mathrm i}
\newcommand{\ee}{\mathrm e}

\newcommand{\E}{\mathbb E}
\newcommand{\ind}{\boldsymbol{1}}

\DeclareMathOperator{\tr}{tr}
\newtheorem{ex}[thm]{Example}
\newcommand{\arxiv}[1]{\href{https://arxiv.org/abs/#1}{arXiv:#1}}
\newcommand{\hx}[1]{\href{https://hexagonmath.org/abs/#1}{Hexagon #1}}
\newcommand{\dd}{\,\mathrm d}

\newcommand{\diag}{\operatorname{diag}}

\newcommand{\OO}{\mathcal O}
\newcommand{\NN}{\mathrm N}
\newcommand{\Cl}{\mathrm{Cl}}
\newcommand{\Gal}{\operatorname{Gal}}
\newcommand{\Sel}{\operatorname{Sel}}
\newcommand{\SL}{\mathrm{SL}}
\newcommand{\bb}{\boldsymbol b}

\newcommand{\proj}{\mathcal N}

\hypersetup{pdftitle={CGI 2.0 — A Gaussian Miscellany. Loops, Root Fibres and Arithmetic Examples},pdfsubject={Complex Geometry of Integers (CGI 2.0)}}
\title[CGI 2.0 --- A Gaussian Miscellany]{CGI 2.0 --- A Gaussian Miscellany\\[2pt]
\large Loops, Root Fibres and Arithmetic Examples}
\author{Rui Hao}
\date{}
\dedicatory{\upshape This is the fifty-fifth paper in the series \emph{Complex Geometry of Integers}.}
\keywords{Gaussian integers, monodromy, cyclic covers, local data, magnetic Laplacian}
\begin{document}
\begin{abstract}
Two Gaussian integers of norm $65$ have the same entire central
phase function but different local Jordan chains at zero phase.
A loop that contracts under every holomorphic map to the
integer-punctured plane acts by a nonzero translation in a shifted
Gaussian system. Other examples concern spectral products on
roots, a finite group, two quadratic twists and a coincidence of all
$27$ probabilities in a three-coordinate distribution. For a family of magnetic
Laplacians on the plane punctured at the Gaussian integers, the
bottom of the spectrum is positive exactly at nonintegral rational
parameters. Both the positive and the zero cases occur on dense sets.
\end{abstract}
\maketitle

\noindent
\textbf{Two points of norm 65.}
The Gaussian integers $4+7\ii$ and $8-\ii$ lie on the same circle
about the origin. For the ideal weight $g$ of Section~\ref{local},
they have the same central coefficient $2\cos((t/2)\log(13/5))$
for every $t$. A shift of twelve units along the real axis
distinguishes their neighbourhoods. Write $\NN z=|z|^2$.
\begin{center}
\small
\setlength{\tabcolsep}{8pt}
\begin{tabular}{@{}lcccl@{}}
\toprule
$z$ & $\NN(z-12)$ & $\NN z$ & $\NN(z+12)$ & Local return at $t=0$\\
\midrule
$4+7\ii$ & $113$ & $65$ & $305=5\cdot61$ & Diagonalizable\\
$8-\ii$  & $17$  & $65$ & $401$ & One block of size two\\
\bottomrule
\end{tabular}
\end{center}
\smallskip
\noindent
Both left neighbours have prime norm. The right weights are $2$ and
$0$, respectively. At zero phase the first local matrix $R$ satisfies
$R^2=-2R$. The second satisfies $R^2=0$ with $R\ne0$. Exponentiation
preserves the Jordan block sizes in both cases.

\medskip
\noindent
\textbf{Two nearby parameters.}
On the Euclidean plane punctured at the Gaussian integers, let the
holonomy of a positive turn about $p$ be
$\exp(2\pi\ii\theta r(p-12))$, with the integer divisor weight $r$
of Section~\ref{local}. For the scalar magnetic Laplacian with the
Friedrichs realization of Section~\ref{gap}, Theorem~\ref{spec} gives
\begin{center}
\small
\setlength{\tabcolsep}{13pt}
\begin{tabular}{@{}lcc@{}}
\toprule
Parameter $\theta$ & Value to eight decimals & Bottom of the spectrum\\
\midrule
$41/99$     & $0.41414141$ & Strictly positive\\
$\sqrt{2}-1$ & $0.41421356$ & Zero\\
\bottomrule
\end{tabular}
\end{center}
\smallskip
\noindent
The parameters differ by only $\sqrt{2}-140/99\approx0.00007214823$.
For $41/99$ we have $m=99$ and $J\equiv41\pmod{99}$, so a periodic
array of punctures carries nontrivial multipliers. For $\sqrt{2}-1$,
irrationality allows arbitrarily large translated boxes in which
all the multipliers are as close to one as desired.

\medskip
\noindent
\textbf{Guide to the examples.}
Sections 1--4 treat Gaussian punctures, Sections 5--8 root covers
and Sections 9--11 reflection and exchange. Sections 12--14 give arithmetic examples.
Sections 15 and 16 each specify a separate analytic model.

\section{A tie at norm sixty-five}\label{local}
Let $\OO=\Z[\ii]$, $X=\C\setminus\OO$ and $\NN\alpha=|\alpha|^2$.
For $\alpha\ne0$ let $g(\alpha)$ count integral ideals $J$ with
$(\alpha)\subsetneq J\subsetneq\OO$, and let $r(\alpha)$ count just
those generated by a positive rational integer. Both weights vanish
at zero. Off both axes $r(x+\ii y)=\tau(\gcd(|x|,|y|))-1$.
On either axis it is $\max(\tau(|\alpha|)-2,0)$ away from zero.
Here $\tau$ counts positive divisors. For $w=g,r$ put
\[
 b^w_t(\alpha)=\sum_{\substack{JK=(\alpha)\\J,K\ne\OO}}^{(w)}
                 (\NN J/\NN K)^{\ii t/2},\qquad
 B^w_t(z)=\sum_{[\alpha]\ne[0]}b^w_t(\alpha)
                     \frac{4z^3}{z^4-\alpha^4}.
\]
The ideal pairs are ordered, integral and subject to the same
restriction on $J$ as in $w$. The second sum uses one representative
per unit orbit. Put $b^w_t(0)=0$. On $|\Im t|\le\delta<1$ the
tail converges normally on compact sets away from the punctures, by the
product of two convergent ideal sums of exponent $2-\delta/2$.
The residues are $b^w_t(\alpha)$. We use the Gaussian setting of
\cite{h45,h46}, with $h=12$, $M=840$, and the marked class $1$. Set
\[
 A(z)=\frac\pi M\cot\frac{\pi(z-1)}M,\qquad B_\pm=B_0^w(z\pm h).
\]
The system and its local matrix at $\alpha$ are
\begin{equation}\label{sys2}
 2\pi\ii Y'=
 \begin{pmatrix}0&A&0\\0&-B_-&B^w_t\\0&0&-B_--B_+\end{pmatrix}Y,
 \qquad
 R_\alpha=\begin{pmatrix}0&\epsilon&0\\0&-a&b\\0&0&-a-c\end{pmatrix},
\end{equation}
where $a=w(\alpha-h)$, $b=b^w_t(\alpha)$, $c=w(\alpha+h)$
and $\epsilon=\ind_{\alpha\in1+M\Z}$.

A positive local return is similar to $\exp R_\alpha$. Indeed with
$S=R_\alpha/(2\pi\ii)$ the recursion for a holomorphic gauge
$P=I+\sum_{n\ge1}P_n\xi^n$ in $\xi=z-\alpha$ has left side
$(nI-\operatorname{ad}S)P_n$ and right side
$\sum_{j+k=n-1}C_jP_k$ for the regular part $\sum C_j\xi^j$.
The eigenvalue differences of $S$ are purely imaginary. The inverses
exist with norm at most $K/n$, and comparison with
$p'=K(\sum\|C_j\|\xi^j)p$, $p(0)=1$, proves convergence.
Exponentiation preserves the block lengths since the distinct real
eigenvalues remain distinct and the exponential has nonzero derivative.
We use \emph{spin} only for the label $(l-1)/2$ of a block of length $l$.

\begin{ex}
Take $\alpha=4+7\ii$ and $\alpha'=8-\ii$. Both have norm $65$.
For $g$ each has precisely the two ordered proper ideal pairs of
norms $5,13$ in either order. Their entire central functions equal
\[
                    2\cos\left(\frac t2\log\frac{13}{5}\right).
\]
The left norms are $113,17$, both prime. The right norms are
$305=5\cdot61$ and $401$, giving right weights $2,0$. Both gates
vanish. The first residue is diagonalizable because its only possible
arrow joins distinct eigenvalues. The second has a length-two block
whenever the cosine is nonzero. At its zeros the two maximal lengths
both equal one. The equality of phases concerns an individual
coefficient, even when known as an entire function.
\end{ex}

\section{What survives a rotation of the lattice}\label{rot}
The scalar one-form $B^w_0(z)\dd z$ is invariant under multiplication
by any Gaussian unit. For the full system the offset and the gate
are held fixed.

\begin{prop}
For either $w$, the identity is the only lattice isometry preserving
the local returns of \eqref{sys2} up to similarity, nonzero scalar
multiples, possible complex conjugation and the inversion due to
orientation. In particular any lift of an isometry respecting the
flat system in this sense induces the identity on the base.
\end{prop}
\begin{proof}
In decreasing order the logarithmic moduli of the eigenvalues have
successive gaps $(a,c)$. Inversion interchanges the gaps. Write an
isometry as $f(z)=Lz+v$ with $Lz=uz$ or $u\bar z$, $u$ a unit,
$v\in\OO$, and $\delta=\det L$. The two gap identities imply
\[
   w(L\alpha+v\pm h)=w(\alpha\pm\delta h)
                   =w(L\alpha\pm\delta Lh)
\]
for every $\alpha$. Thus both $v\pm(h-\delta Lh)$ are additive
periods. A nonzero period $d$ would give $w(4d)=w(0)=0$,
contradicted by the strict intermediate ideal $(2)$.
We obtain $v=0$, $Lh=\delta h$. The only remaining reversing
map is $z\mapsto-\bar z$. At $1$ one has $a=b=0$ and
$\epsilon=1$, since $-11$ is inert and $1$ a unit. At $-1$
both arrows vanish. The different block lengths exclude this map.
\end{proof}

If the offset and the gate are rotated with the plane, replacing them
by $uh$ and $u^{-1}A(u^{-1}z)$, pullback gives the old equation.
This checks exactly which background has been fixed.

\section{A loop invisible to every holomorphic projection}\label{hol}
Let $m_p$ denote a based positive meridian of $p$. In this section
and the next, write paths in order of traversal, with
$[P,Q]=PQP^{-1}Q^{-1}$. Column transport therefore satisfies
$T_{PQ}=T_QT_P$. Consider the three noncollinear units in
\[
                 \gamma=[m_{\ii},[m_{-\ii},m_1]].
\]
\begin{prop}
Every holomorphic $f:X\to\C\setminus\Z$ sends $\gamma$ to a
contractible loop. The two unshifted forms $B^g_0\dd z,B^r_0\dd z$
have zero iterated integrals on $\gamma$ in every positive length.
In the strict Gaussian system \eqref{sys2} at zero phase, $\gamma$
acts on $Y_1/Y_2$ in the plane $Y_3=0$ by a nonzero translation.
\end{prop}
\begin{proof}
First classify the maps. At each puncture the great Picard theorem
excludes an essential singularity and the open mapping theorem
applied to $1/f$ excludes a pole, since a pole would force large
integer values nearby. The entire extension satisfies
$f^{-1}(\Z)\subset\OO$. The functions
$f(p+\zeta)-f(p)$ for $p\in f^{-1}(\Z)$ on $|\zeta|<1/2$ omit
$1,-1$ and vanish at the centre. Montel's theorem bounds their
derivatives there. Indeed a spherically convergent subsequence has
finite limit at zero and hence converges ordinarily on a smaller
disc about zero. Apply the theorem of Bergweiler and Eremenko
\cite[Theorem 1]{be} that a nonlinear entire function has unbounded
derivative on the preimage of any unbounded set. A nonconstant $f$
must be affine. Taking its preimages of $0$ and $1$ gives precisely
\[
               f(z)=(z-a)/b,\qquad a,b\in\OO,\quad b\ne0 .
\]
Its integer preimages lie on a line. At least one of the three
meridians contracts, so the bracket contracts.

Both unshifted forms extend across all three units. Their iterated
integrals are homotopy invariant there, since holomorphic one-forms
on a curve are closed and pairwise wedge to zero \cite{chen}.
For the last claim the scalar equation on this invariant plane is
\[
       2\pi\ii S'=A+B^g_0(z-12)S,\qquad S=Y_1/Y_2.
\]
At $1$ the linear coefficient is regular and the gate has residue
one. A local integrating factor gives a translation $s\ne0$,
rescaled by the chosen stem. At $\pm\ii$ the shifted norms are
$145=5\cdot29$, so each affine slope is $\ee^2$. Under the stated
path convention, bracketing a map of slope $a$ with a translation
$u$ gives the translation $(a^{-1}-1)u$. Our loop translates by
$(\ee^{-2}-1)^2s$.
\end{proof}

The obstruction concerns maps to the integer-punctured plane.
There are faithful rank-two systems defined directly on $X$
\cite{h29,h31}.

\section{Two blocks read together}\label{mix}
Use coordinates $x=Lz$, with $L$ any nonzero Gaussian integer.
For each Gaussian divisor $\lambda$ of $L$, including associates,
take \eqref{sys2} at $t=0$ in the variable
$v=\lambda z=x/(L/\lambda)$, for both weights. Put
\[
 a=5+2\ii,\qquad b=2+5\ii,\qquad
 C_2=[m_a,m_b],\qquad C_3=[m_a,[m_b,m_0]].
\]
Every individual block returns the identity on both words. In fact
$a,b$ are nonassociate Gaussian primes of norm $29$. If $L/\lambda$
is a nonunit, at least one image is off the lattice and regular.
For unit multipliers the table gives the three norms in the order
$v-12,v,v+12$. Negating the multiplier reverses each triple.
\[
 \begin{array}{c@{\qquad}cc}
 \toprule
 v & a & b\\\midrule
 x     &(53,29,293)&(125,29,221)\\
 \ii x &(221,29,125)&(293,29,53)\\
 \bottomrule
 \end{array}
\]
Each row contains an all-prime triple away from the gate. Hence one
letter contracts in every block. The word $C_2$ survives the projection $(x-a)/(b-a)$, as is seen
by filling all target punctures except $0,1$ and using simple disjoint
stems for the two meridians.

There is a mixed measurement using the existing coefficients.
For $B_*=B^g_0+B^r_0$ define
\[
 \eta_u=\frac{B_*(ux-12)}{2\pi\ii}\dd(ux),\qquad
 \omega_H=\eta_1+\eta_{-1},\qquad
 \omega_V=\eta_{\ii}+\eta_{-\ii}.
\]
The period vectors at $a,b,0$ are $(0,7),(7,0),(24,24)$.
For example the sites of norms $125$ and $221$ in the table
have $(g,r)=(4,1),(2,0)$. The corresponding ideals over $5$
in the first case have exponents $2,1$. At $12$ the weights
are $(8,4)$.

Form the series with noncommuting letters $H,V$ whose coefficients
are the time-ordered iterated integrals of $\omega_H,\omega_V$,
in order of increasing time. Splitting the time simplex at a
concatenation multiplies series in traversal order. If two series
start with $1+P+\cdots$ and $1+Q+\cdots$ in positive degrees
$i,j$, expansion of their group commutator gives $PQ-QP$ in
degree $i+j$ and zero in lower positive degrees. Thus the first
nonzero terms on $C_2,C_3$ are respectively
\[
                    49[V,H],\qquad1176[V,[H,V]] .
\]
Here brackets in the series are algebra commutators.
The mixed integrals retain the ordering between blocks. The separate
terminal return matrices on these two words contain no such terms.

\section{A turn about zero from two loops of winding zero}\label{recover}
At level $m$ the cover is $w\mapsto w^m$ over $X$, with base point
$1/2$ and positive real lift. A loop lifts closed on all levels
exactly when its winding $\nu$ about zero vanishes. For the matrix
formulas in this and the next section use products in matrix order,
so the rightmost path is traversed first. Choose based positive
meridians $s_j$, fix $z_0=-11+\ii$, and put
\[
     t=s_0,\qquad w=s_2s_{z_0}^{-1}.
\]
Both $w$ and $twt^{-1}$ lift closed on every level. The path $t$
itself does not.

\subsection*{The input}
Use the three-dimensional blocks of \eqref{sys2} at zero phase.
We also allow the integer block, obtained by using the function
\[
 B(z)=\sum_{n\ge2}(\tau(n)-2)
            \left(\frac1{z-n}+\frac1{z+n}\right)
\]
in place of the zero-phase Gaussian kernel. Its weights $w_U$
are those of $r$ on the real line and zero elsewhere. The following
pairs list the left and right diagonal exponents before the minus sign.
For products they add and for inverses they change sign.
\[
 \begin{array}{c@{\qquad}ccc}
  \toprule
        &w_U&r&g\\ \midrule
 s_0 &(4,4)&(4,4)&(8,8)\\
 s_2 &(2,2)&(2,2)&(10,4)\\
 s_{z_0}&(0,0)&(0,0)&(6,0)\\
 w &(2,2)&(2,2)&(4,4)\\ \bottomrule
 \end{array}
\]
For example $12=2^2\cdot3$ has Gaussian exponents $4,1$.
The norms of $z_0-12$ and $z_0+12$ are $530=2\cdot5\cdot53$
and $2$. The nonreal letter makes the last pair balance.

We give the optional period data explicitly. In a marked basis put
\[
 U=\begin{pmatrix}1&2\\0&1\end{pmatrix},\quad
 V=\begin{pmatrix}1&0\\-2&1\end{pmatrix},\quad
 Z=U^2,\quad A_*=VU^2V^{-1}
       =\begin{pmatrix}9&4\\-16&-7\end{pmatrix}.
\]
The period representation takes $s_0,s_1,s_2,s_{z_0}$ to
$Z,V^2,A_*,I$. These choices specify the marking. Write $e(M)$
for the identity in pure triples, $M$ in a pure period block and
$I_3\otimes M$ in a coupled six-dimensional block. We assume a known
decomposition, in one common basis. With $x=\ee^{-2}$ write
$\Lambda_p=\diag(I,pI,p^2I)$ with equal block sizes.
The allowed coupled blocks are upper block triangular and satisfy
two requirements in the marked basis.
\begin{itemize}
\item $T=\rho(t)e(Z)^{-1}$ commutes with every $e(M)$ and has
      diagonal $\Lambda_p^2$.
\item $R=\rho(w)e(A_*)^{-1}$ has diagonal $\Lambda_p$.
\end{itemize}
Here $p=x$ for the integer, $r$ and coupled integer blocks and
$p=x^2$ for $g$. On the pure period block $R=T=I$.
The weight table proves the requirements for the triples.

For clarity, a family giving exactly the coupled integer blocks can
be specified on the free meridians. Use auxiliary letters $g_j$,
$s_0=g_0^2$, $s_1=g_1^2$, $s_2=g_1g_2^2g_1^{-1}$ on the real
slice. These formulas specify the words for evaluating the matrices.
Assign to $g_j$ an upper triangular matrix $S_j$ by taking successive
principal square roots of the integer meridians, removing the prefix
$S_1$ by conjugation before the root for $j=2$. Let $L_j$ be the
logarithm of the unipotent part of $S_j$ and $E_j$ be $U$ for
even $j$ and $V$ for odd $j$. For two fixed scalars $\alpha,\beta$
use
\begin{equation}\label{coupling}
  C_j=(S_j\otimes E_j)
       (I+(\alpha L_j+\beta L_j^2)\otimes(E_j-I)).
\end{equation}
Evaluate the displayed words in the $C_j$ and put the nonreal
meridian equal to the identity on this block. The $L_j$ are strictly
upper triangular and $L_0=0$ by distinct eigenvalues. This gives
both requirements, independently of the off-diagonal entries.

\begin{prop}
In the indicated basis the two inputs $\rho(w)$ and
$\rho(twt^{-1})$ determine the full matrix $\rho(t)$.
\end{prop}
\begin{proof}
All the quantities on the right in
\[
 B=e(Z)^{-1}\rho(twt^{-1})e(Z)e(A_*)^{-1}
\]
are available, and commutation gives $B=TRT^{-1}$.
Define $d_k$ by
\[
  \sum_{k=0}^3d_k z^k=\prod_{c\in\{x,x^2,x^4\}}\frac{z-c}{1-c}.
\]
Then the answer is
\[
 \rho(t)=\left(\sum_{k=0}^3 d_k R^{-k}B^k\right)^{-1}R^2e(Z).
\]
Indeed diagonalize $R$ to $\Lambda_p$ by a block unitriangular
matrix, possible since the three diagonal scalars are distinct.
In this basis $R^{-k}B^k=(R^{-k}TR^k)T^{-1}$. The diagonal of
the expression in parentheses is $R^2$ and its three upper blocks
are multiplied by $p^k,p^k,p^{2k}$. The polynomial retains the
constant and kills the other modes. Thus the sum is $R^2T^{-1}$,
an identity that persists in the original basis and is immediate
in a pure period block.
\end{proof}

This interpolation is exact. We give no bound on sensitivity to errors in the two matrices. The diagonal information matters. In a class of representations
with unrestricted zero spectrum, replacing $\rho(\gamma)$ by
$c^{\nu(\gamma)}\rho(\gamma)$ for $c\in\C^\times$ leaves all
full-tower loops unchanged and multiplies $\rho(t)$ by $c$.

\section{One amplitude in every nonzero frequency}\label{fft}
Use $Z,V$ of Section~\ref{recover} and set $W=V^2-I$.
Assume a marked insertion $X_c=cW$ on the two-dimensional period
space. For $0\le j<m$ consider the trace from two oriented arcs
\[
 F_{m,c}(j)=\tr(X_cZ^j W Z^{m-j})=256c\,j(m-j).
\]
Indeed $W^2=(Z-I)^2=0$ and $\tr(W(Z-I)W(Z-I))=256$.
In the coupled model \eqref{coupling} the insertion can select
either coefficient. In a fixed tensor basis at a meridian with
unipotent $S_j$ and $E_j=V$, the logarithm of $C_j$ is
\[
 L_j\otimes I+I\otimes(V-I)
      +(\alpha L_j+\beta L_j^2)\otimes(V-I).
\]
This follows from commuting factors and $(V-I)^2=0$.
Half the trace of an off-diagonal block in position $(k,l)$ gives
$(L_j)_{kl}$.
A nonzero $12$ entry permits division to isolate $\alpha W/2$ after
subtracting the scalar block. If both adjacent entries are nonzero,
the $13$ block, after removing the scalar and linear terms, gives
$\beta W/2$ on division by their product. For instance a based
square root at the integer $841=29^2$ has both arrows, by the
prime endpoints $829,853$ and the gate. To use that letter one
must supply its matrix in this basis, or give the meridians through $841$ with
the prefix convention $P_1=I$, $P_{j+1}=P_j g_j$,
$s_j=P_jg_j^2P_j^{-1}$.

Subtract the mean and take Fourier coefficients with factor $1/m$
and negative exponent. Since the cyclic second difference of
$j(m-j)$ is $2(m\ind_{j=0}-1)$, the nonconstant coefficients are
\[
          \widehat F_{m,c}(k)=-128c\,\csc^2(\pi k/m),\qquad
          1\le k<m .
\]
At $m=6$, $c=1$, the two primitive frequencies give $-512$ each
and $k=3$ gives $-128$. Each recovers the same scalar.
The quadratic profile is a rescaled periodic Bernoulli polynomial,
as follows by expanding $B_2(x)=x^2-x+1/6$ \cite{dlmf}.
Ordinary traces of words in \eqref{coupling} are independent of
$\alpha,\beta$ since their diagonal blocks are. The marked
insertion is an extra operation.

\section{Only two fixed window ratios survive every spectral norm}\label{norm}
On the $m$th roots of unity let $D(z)=2-z-z^{-1}$ and put
\[
 A_m(z)=\sum_{j=0}^{m-1}\frac{m-1-2j}{2m}z^j,\qquad
 G_m(z)=A_m(z)A_m(z^{-1}).
\]
Multiplying by $1-z$ gives $1-m^{-1}\sum_{j=0}^{m-1}z^j$.
Thus both functions vanish at one and elsewhere take the values
$1/(1-z)$ and $1/D(z)$, respectively. For $d\mid m$ take
the spectral norm $\proj_{m,d}F(y)=\prod_{z^{m/d}=y}F(z)$
on $y^d=1$. Each family descends by this norm,
using $\prod_{z^r=y}(1-z)=1-y$ and handling the zero branch separately.

\begin{prop}
Fix an integer $q\ge2$ and $c\ne0$. For $F=A$ or $G$, the family
$cD(z^{m/q})F_m(z)$ descends to its namesake for every
$q\mid d\mid m$ exactly for
\[
                       (q,c)=(2,1/4),\ (3,1/3).
\]
\end{prop}
\begin{proof}
On every fibre the multiplier is the same number $cD(y^{d/q})$.
Take $m=2q$, $d=q$. At each nontrivial $q$th root we require
$(cD(y))^2=cD(y)$, hence $cD(y)=1$. For $q\ge4$ the angles
$2\pi/q$ and $4\pi/q$ already give distinct values. For $q=2,3$
the nonzero value is respectively four or three. The resulting
multipliers are zero or one on every fibre, which suffices.
\end{proof}

For $8$ down to $4$, a quarter window would require $c=1/2$
at $\ii$ and $c=1/4$ at $-1$. Here is a separate warning for
averages. On four positions indexed from zero, adjacent pairs
are $(0,1),(2,3)$, while the squaring fibres are $(0,2),(1,3)$.
The data $(1,-1,1,-1)$ give $(0,0)$ and $(1,-1)$ under the two
averages.

\section{The variance left by averaging before multiplication}\label{var}
Choose a finite list of compatible units $a_j$ modulo all positive
integers. Compatibility means that the choice at level $m$ reduces to
that at every $d\mid m$. Let $w_j>0$, $\sum w_j=1$, and
$Q_m(z)=\sum_jw_jD(z^{a_j})$. Each summand without its weight
descends individually because a unit permutes the relevant lifts.
For $z^2=y$, $z^{2d}=1$, write $u_j=z^{a_j}+z^{-a_j}$.
All steps are odd at level $2d$, so the two values of $Q_{2d}$
are $2\mp\sum w_j u_j$, while $D(y^{a_j})=4-u_j^2$. Hence
\[
       (\proj_{2d,d}Q_{2d})(y)-Q_d(y)
             =\sum_{i<j}w_iw_j(u_i-u_j)^2 .
\]
This vanishes at all levels exactly when each $a_j$ equals $a_1$
up to a global sign. Indeed take primitive roots at even factorial
levels. Equality of the two real cosines gives equality of the
exponents up to sign at that level. For each pair one sign occurs
on a cofinal subsequence, proving the assertion at every modulus.

For example take the identity, the sign change on the prime-power
components for $\{3,7,13,17\}$, the one for $\{2,5,11,13,17\}$,
and their product. Use the Chinese remainder theorem on each level. Modulo $30$ the steps are
$1,11,19,29$. At a primitive fifteenth root the two cosine classes
are distinct on a primitive lift, so the defect is positive. At an
order-three root there is only one class up to sign on an order-six
lift, and the defect vanishes.

\section{An exchangeable pair with a negative reflection product}\label{mod}
Consider the factor at $13$ of the residue experiment for two
positive distances $12,24$ in \cite{h32}. Keep this prime outside
the fixed congruence conditions. All that is needed here is a uniform
unit $Q$ modulo $13$. Put $X_d=\ind_{13\mid Q^2+d^2}$. Direct
squaring gives
\[
       \{X_{12}=1\}=\{Q=\pm5\},\qquad
       \{X_{24}=1\}=\{Q=\pm3\}.
\]
The indicators have equal mean $1/6$ and are mutually exclusive.
The joint law is invariant under the exchange $\theta$ of the two
coordinates. The test $F=X_{12}-1/6$ nevertheless gives
\[
                    \E[(\theta F)F]=-1/36 .
\]
Thus this exchange fails reflection positivity, which would require
$\E[\overline{\theta F}F]\ge0$ for every test on the first side.
The reflection used here interchanges the two specified distances.
Pairing $d$ with $-d$ gives identical indicators instead.

\section{An obstruction to symmetric averaging}\label{mean}
Reduce the matrices $U,V$ from Section~\ref{recover} modulo three.
They become
\[
 U=\begin{pmatrix}1&2\\0&1\end{pmatrix},\qquad
 V=\begin{pmatrix}1&0\\1&1\end{pmatrix}
 \quad\text{in }G=\SL_2(\F_3).
\]
The group has order $8\cdot3=24$ by counting columns.
Let $J=\left(\begin{smallmatrix}0&-1\\1&0\end{smallmatrix}\right)$,
$K=UJU^{-1}$, $L=UKU^{-1}$. Multiplication gives
$J^2=K^2=L^2=-I$ and $JK=-L$.
The group $Q_8=\{\pm I,\pm J,\pm K,\pm L\}$ is normalized by
$U$ and together they generate $G$, by order. The quotient map
$\pi:G\to\F_3$ is chosen with $\pi(U)=1$. It is the
abelianization since $[U,J]=KJ^{-1}$ and its conjugates generate
$Q_8$. Conjugation by $J$ exchanges $U,V$, so $\pi(V)=1$.

\begin{prop}
There is no deterministic symmetric function $m:G^2\to G$,
equivariant under simultaneous conjugation, satisfying
$\pi(m(A,B))=(\pi(A)+\pi(B))/2$.
\end{prop}
\begin{proof}
The pair $(U,V)$ would have output commuting with $J$. A matrix
commuting with $J$ is $aI+bJ$ and has determinant $a^2+b^2$.
Over $\F_3$ the determinant-one solutions are $\pm I,\pm J$.
They all project to zero, whereas the required average is one.
\end{proof}
This deterministic formulation leaves ordered and randomized rules open.
It concerns an operation on single group elements, independently
of any law on a lattice.

\section{Eight steps and their reflection}\label{eight}
Keep this pair of matrices and label the two positive coordinate
steps by $U,V$. Use $u,v$ for their inverses. Evaluate a word by
multiplication in writing order. Reflect its path in the first
coordinate, which exchanges $U,u$ and fixes $V,v$. In this constant
background one may translate the original path into the positive
half-plane without changing its matrices. For the balanced words
\[
              W=UVUVuvuv,\qquad \theta W=uVuVUvUv
\]
direct multiplication gives
\[
          M(W)=\begin{pmatrix}2&2\\2&1\end{pmatrix},
                \qquad M(\theta W)=I .
\]
On the eight nonzero vectors of $\F_3^2$ these fix zero and eight
vectors, respectively, since $\det(M(W)-I)\ne0$. Subtracting
$1/2$ from the normalized permutation trace gives two readings
whose product is $-1/4$. The paths are reflected before substitution
of the matrices. No reflection-invariant probability law is assumed.

The eight-step example is shortest for this particular test.
A nonempty cyclically reduced word of zero displacement must use
both axes and can be cyclically moved to start with $U$.
Cyclic changes preserve both traces. Append letters from
$\{U,u,V,v\}$, omitting the inverse of the last one. Reject a final
$u$ and require equal counts of each letter and its inverse. The
resulting small enumeration, with all strings starting at $U$
retained, gives
\[
 \begin{array}{c@{\qquad}rrr}
 \toprule
 \text{length}&4&6&8\\ \midrule
 \text{balanced and cyclically reduced}&2&6&54\\
 \text{different fixed-point counts}&0&0&8\\
 \bottomrule
 \end{array}
\]
Odd lengths cannot balance. The companion program checks the table
by enumerating even the strings with immediate reversals before
discarding them. Neither this fixed-background test nor the
two-indicator test is a statement about the random fields of
\cite{h49}.

\section{Identical local tests and ranks two apart}\label{twists}
For an odd prime $q>17$ encode its splitting signs by
\[
 B(q)=\sum_{j=1}^7 2^{j-1}
       \ind_{\left(\frac{\ell_j}{q}\right)=-1},\qquad
 (\ell_1,\ldots,\ell_7)=(2,3,5,7,11,13,17).
\]
This is the Frobenius vector, written as an integer, in
$K=\Q(\sqrt{\ell_1},\ldots,\sqrt{\ell_7})$.
Take $p=41$ and $p'=460872761=p+840\cdot548658$.
The six primes are listed below.
\[
\begin{array}{r@{\qquad}rrr}
 \toprule
 &-12&0&12\\ \midrule
 p&29&41&53\\
 p'&460872749&460872761&460872773\\
 B\text{ in either row}&83&122&7\\
 \bottomrule
\end{array}
\]
Trial division through the integer square roots and Euler's criterion
suffice to check the table. All six numbers are $1\bmod4$.
At each, $r=0$ and $g=2$ with both ideal factors of equal norm.
Thus the two central matrices in \eqref{sys2} agree for either
choice of weight, for every phase and even for any common choice of
the residue class modulo $840$.

\begin{prop}
The curves $E_d:y^2=x^3-d^2x$ at $d=p,p'$ have full
$2$-Selmer dimension four over $\F_2$. Their ranks over $\Q$
are two and zero, respectively.
\end{prop}
\begin{proof}
Both primes are $1\bmod8$, so the dimension follows from the
classical two-descent computation recorded in
\cite[Proposition 2.3]{ett}. Full rational two-torsion and
$E_d(\Q)/2E_d(\Q)\hookrightarrow\Sel_2(E_d/\Q)$ give rank at
most two.

At $41$ take $(-9,120)$ and $(841,24360)$ on the curve, together
with $(0,0)$ and $(41,0)$. Use the two square classes $(x,x-41)$
in the Kummer map, replacing a vanishing factor by the product of
the other two at a root. The four pairs are
\[
             (-1,-2),\quad(1,2),\quad(-1,-41),\quad(41,2).
\]
They are independent. The $41$-valuations force the last two
coefficients in a relation to vanish. The first sign then forces
the first coefficient to vanish and the remaining $2$-valuation
forces the second one to vanish. The dimension bound is attained.

For odd squarefree $d$ let
\[
 N_k(d)=\#\{(u,v,w)\in\Z^3\mid u^2+2v^2+kw^2=d\}.
\]
The unconditional implication of Tunnell's theorem
\cite[pp.~324--325 and Section 3]{tunnell} gives rank zero
if $N_{32}-N_8/2\ne0$. For $p'$ we obtain
\[
                   N_8=134816,\qquad N_{32}=67248,
             \qquad N_{32}-N_8/2=-160.
\]
For a reproducible sum, run $0\le w\le\sqrt{d/k}$ and
$0\le v\le\sqrt{(d-kw^2)/2}$. If $d-kw^2-2v^2=u^2$ for an
integer $u\ge0$, add $2^{\ind_{u>0}+\ind_{v>0}+\ind_{w>0}}$.
The file \texttt{ternary\_counts.py} also sums in a second
order by fixing $u,w$ and testing the remaining square.
\end{proof}

At $41$ the two counts are $32,16$. The vanishing difference alone
would not supply the rank lower bound. These calculations compare
the listed local data with the actual ranks. Keeping the absolute
site already distinguishes the inputs. For a different question
about points on twists see \cite{h34}.

\section{Equal splitting signs and different cubic readings}\label{cubic}
Use the field $K$ of Section~\ref{twists}. Fix the three quadratic
subfields $F_i=\Q(\sqrt{d_i})$ used in \cite{h44}. We keep them
labelled throughout. Define $f_i(T)=T^3-T^2+B_iT+C_i$ by
\[
\begin{array}{r@{\quad}rrr@{\quad}r}
\toprule
d_i & B_i & C_i & \operatorname{disc} f_i&
                    \text{irreducible modulo}\\\midrule
4641 &-14&21&4641&2\\
24310&-176&-704&97240\cdot8^2&3\\
510510&-320&1572&2042040\cdot6^2&23\\
\bottomrule
\end{array}
\]
The three cubics give explicit coordinates
$\psi_i:\Cl(F_i)\to\F_3$, up to choice of sign.
Here is the verification. Each reduction in the last column has no
root. The discriminants
$B_i^2-4B_i^3+(4-18B_i)C_i-27C_i^2$ are positive nonsquares,
so the splitting fields have group $S_3$, quadratic subfield $F_i$
and cyclic degree three over $F_i$. They are totally real. Inertia
containing a three-cycle would force a triple root after reduction.
Characteristic three is excluded by the coefficient of $T^2$.
In other characteristics a triple root would force a common prime
divisor of $3B_i-1$ and $27C_i+1$, whose gcd is one in each row.
Thus the cyclic extensions are unramified at all places.
Artin reciprocity gives the asserted quotient characters \cite{artin}.
Quadratic conjugation changes their signs.

For a prime ideal $\mathfrak P$ of $K$ use coordinates
\[
       \lambda_i(\mathfrak P)=
            2^{-6}\psi_i\big([N_{K/F_i}\mathfrak P]\big)
                    \quad\text{in }\F_3,
\]
extended additively to ideal products. For a prime $q>17$ a coordinate
above $q$ is nonzero exactly when $f_i$ has no root modulo $q$.
Indeed no such prime divides the displayed discriminants. With no
root Frobenius is a three-cycle, so $q$ splits in $F_i$ and both
primes have nonzero character. The relative residue degree in $K$
is a power of two, hence a unit modulo three. Three roots give
trivial Frobenius. One root gives a transposition and the prime
in $F_i$ is inert, hence principal.

Both $43$ and $797$ have $B(q)=15$. The vectors of numbers of roots
are $(0,0,0)$ and $(3,0,0)$. In the first polynomial the roots
modulo $797$ are $80,304,414$. Thus equality of the full quadratic
splitting vectors leaves different sets of nonzero cubic coordinates.
Only the indicated quotients of the class groups enter this test.

\section{A hit and a miss with all probabilities equal}\label{prob}
Fix $m=840k+1$ and take endpoints $a=m-42$, $b=m+42$. Require the
centre to be composite and both endpoints prime. The two rows
\[
\begin{array}{r@{\qquad}rrr}
\toprule
 k&a&m&b\\\midrule
1781&1495999&1496041&1496083\\
911041&765274399&765274441&765274483\\
\bottomrule
\end{array}
\]
give a hit and a miss. The centres are $19\cdot71\cdot1109$ and
$37\cdot127\cdot162859$, and the second right endpoint is
$43\cdot881\cdot20201$. The other three endpoints are prime.

For each endpoint $n$ choose uniformly among \emph{all} integral
ideal divisors of $(n)$ in $K$, including the unit and $(n)$ itself.
The two choices are independent. Record the two triples of
Section~\ref{cubic}.
\begin{prop}
The two rows give identical joint distributions, each supported on
$27$ outcomes. The numbers of possible right ideals are $2^{64}$
and $2^{192}$.
\end{prop}
\begin{proof}
The required prime data are
\[
 \begin{array}{r@{\qquad}cc}
 \toprule q&B(q)&(\# f_i^{-1}(0)\text{ in }\F_q)_{i=1}^3\\
 \midrule
 1495999,\ 765274399 &42&(1,1,1)\\
 1496083,\ 43        &15&(0,0,0)\\
 881,\ 20201         &74&(1,1,1)\\ \bottomrule
 \end{array}
\]
The last column is $\deg\gcd(f_i,T^q-T)$ in each position.
All these sign vectors are nonzero, so Frobenius has order two
and the $128$-degree field has $64$ primes of degree two above
each $q$. All left triples vanish.

For $1496083$ and $43$ the three coordinates are nonzero on every
prime above $q$. The three sign characters of $\Gal(K/\Q)$ have
independent binary rows, of masks $106,117,127$ by the factorizations
of $d_i$. Conjugation therefore produces all eight sign triples equally
often. In detail the stabilizer fixes each nonzero coordinate and
lies in the common sign kernel. Quotienting by this stabilizer leaves
eight prime ideals for each sign vector. Each prime occurs to
exponent one, so the uniform ideal choice includes it by an independent
fair bit. The factors $881,20201$ add $128$ zero columns, which do
not affect a normalized distribution.
\end{proof}

For an exact check, in the group algebra of $\F_3^3$ the right
law in either row is
\[
           2^{-64}\prod_{s\in\{\pm1\}^3}(1+[s])^8 .
\]
Every triple occurs since the signs span $\F_3^3$ and copies can be
used twice. Starting with $n(0)=1$ and zero elsewhere, replace
$n(x)$ simultaneously by $n(x)+n(x-s)$ for each copy of $s$.
The probability that both triples vanish is
\[
                    \frac{341606372689808953}{9223372036854775808}.
\]
For a right-hand sample space of size $N$ and zero probability
$p_0$ as above, omitting the two extreme ideals would give
$(Np_0-2)/(N-2)$. The two sizes of $N$ then give different readings. This example compares probability laws across different
integers. The marked recovery at $43$ in \cite{h44} retains different
data. The endpoints in the present table are separated by $84$.

\section{Two windows order the same models differently}\label{haar}
Consider the following explicit comparison on the alternating group
$A_4$. In a stationary two-sided continuous-time walk start with the
uniform law. Give each of the eight three-cycles jump rate $2A$
and each of the three double transpositions rate $4B$, by left
multiplication. Take $A,B>0$. For the standard three-dimensional
representation let $\chi$ be its real character. It is the number
of fixed letters minus one, so its values at the identity, a
three-cycle and a double transposition are $3,0,-1$.

The generator on this representation is scalar by centrality and
irreducibility. The character inner product is one, directly from
$3^2+3=12$, and the normalized generator trace gives the eigenvalue
$-\lambda=-16(A+B)$. Thus, writing $D_t$ for the walk,
\[
                  \E[\chi(D_s)\chi(D_t)]=\ee^{-\lambda|t-s|}.
\]
For real windows at positive times use the two arguments $s+r/2$
and $-u-r/2$ with $r>0$. Integrating the reflected correlation gives
\[
        Q_\lambda(f)=\ee^{-\lambda r}
                \left|\int_0^\infty f(s)\ee^{-\lambda s}\dd s\right|^2 .
\]
This formula fixes the common normalization. A common positive
endpoint factor would multiply both readings.

On $[a,a+w]$ let $C$ be the constant $w^{-1/2}$ and $H$ the
same value on the first half and its negative on the second.
Both vanish off the interval and both have $L^2$ norm one.
Elementary integration yields
\[
 Q_\lambda(C)=\ee^{-\lambda(r+2a)}
        \frac{(1-\ee^{-\lambda w})^2}{\lambda^2 w},\qquad
 \frac{Q_\lambda(H)}{Q_\lambda(C)}=\tanh^2(\lambda w/4).
\]
Take $r=a=w=1/8$. Compare $(A,B)=(1/16,1/16)$ and
$(1/16,1/8)$ with $\lambda=2,3$ respectively.
\[
 \begin{array}{c@{\qquad}rrr}
 \toprule
 f& Q_2(f)& Q_3(f)& Q_3(f)/Q_2(f)\\ \midrule
 C&0.046224935&0.028219657&0.610486\\
 H&0.000180097&0.000246578&1.369142\\
 \bottomrule
 \end{array}
\]
The values are rounded. For example the alternating sums for
$\exp(-\lambda/16)$ through degrees $23,24$ enclose all entries
by using $1-\exp(-\lambda/8)=(1-\exp(-\lambda/16))(1+\exp(-\lambda/16))$. The increase for the Haar window comes
from the relative cancellation of its two halves. In fact
$H-\tanh(1/16)C$ has zero reading at $\lambda=2$ and a strictly
positive one at $\lambda=3$. These comparisons concern this
specified correlation kernel. Deriving rates from a microscopic
model requires separate limiting hypotheses.

\section{Dense sets of angles with and without a spectral gap}\label{gap}
We now work with the Euclidean metric on $X=\C\setminus\Z[\ii]$.
Use $v=(w_U,r,g)$ from Sections~\ref{local} and \ref{recover}.
At a puncture $p$ write
\[
  C(p)=(v(p-12),v(p+12)).
\]
For $m\ge2$ and $\bb\in(\Z/m\Z)^6$, prescribe the holonomy of a
flat unitary line bundle around $p$ to be
$\exp(2\pi\ii\,\bb\cdot C(p)/m)$. This defines a character since
meridians freely generate the fundamental group, as seen by
exhaustion by punctured discs with compatible stems. Denote by
$\Delta_{\bb}$ the nonnegative operator given by the Friedrichs
closure of $\int_X|\nabla u|^2$ on smooth compactly supported
sections. The subscripts $L,R$ distinguish the two shifted arguments.

\begin{thm}\label{spec}
Set $J=b_{r,L}+b_{r,R}+2b_{g,L}+2b_{g,R}$ modulo $m$.
If $J\ne0$, the bottom of the spectrum is positive.
If $J=0$, the essential spectrum is $[0,\infty)$.
For the single family of holonomies $\exp(2\pi\ii\theta r(p-12))$,
the bottom is positive precisely for $\theta\in\Q\setminus\Z$.
\end{thm}

\begin{proof}
\emph{A periodic collection of nontrivial holonomies.}
Require both coordinates of $p-12$ to be $3^{m-1}\bmod 3^m$
and both of $p+12$ to be $7^{m-1}\bmod7^m$.
The Chinese remainder theorem gives a translate of the square
sublattice of spacing $L=21^m$. The two shifts are off both axes.
On the respective sides the inert prime $3$ or $7$ occurs with
exponent exactly $m-1$ in both the ordinary coordinate gcd and
the Gaussian ideal. Hence the two divisor counts before subtraction
are multiples of $m$, so both triples are $(0,-1,-2)$ modulo $m$.

For $J\ne0$ put $\delta=\operatorname{dist}(J/m,\Z)>0$.
Each open unit disc about such a centre contains only that puncture.
The angular Fourier modes have shifted frequencies of magnitude at
least $\delta$. Since the radius is at most one, integration yields
\[
                 \int_{\mathrm{disc}}|u|^2
                   \le\delta^{-2}\int_{\mathrm{disc}}|\nabla u|^2 .
\]
This is the single-flux estimate underlying magnetic Hardy
inequalities \cite{lw}. Tile by squares of side $L$ with these
centres. On one such square $S$ put $f=|u|$ and let $c$ be its
mean. For test sections $f$ extends across the punctures, and
$|\nabla f|\le|\nabla u|$ almost everywhere. Use the square
Poincar\'e inequality and
$\pi c^2\le2\int_{\mathrm{disc}}(f^2+(f-c)^2)$ to obtain
\[
 \int_S f^2\le
 \left[\left(1+\frac{2L^2}\pi\right)\frac{L^2}{\pi^2}
               +\frac{2L^2}{\pi\delta^2}\right]\int_S|\nabla u|^2.
\]
The sum over squares gives the gap.

\emph{Large regions with trivial holonomy.}
Let $J=0$. In any prescribed box collect its finite set of punctures
$F$ and take the union of $F-12$ and $F+12$, removing duplicate
offsets. Assign a distinct prime $\ell_d\equiv3\bmod4$ to each
offset $d$. Choose a lattice translation $z$ such that both
coordinates of $z+d$ are congruent to $\ell_d^{m-1}$ modulo
$\ell_d^m$, simultaneously for all $d$. There are arbitrarily
distant solutions by the Chinese remainder theorem. The same count
as above makes every holonomy in the box trivial, so a parallel
unit frame exists there.

In this frame an ordinary smooth function supported compactly in
the box belongs to the form domain even when nonzero at the holes.
At each of the finitely many holes use a logarithmic cutoff from
radius $\epsilon^2$ to $\epsilon$, of energy
$2\pi/\log(1/\epsilon)$, and then smooth the corners. These
cutoffs converge in the required form approximation for each fixed
box. Integration by parts against the puncture-avoiding core and
density show that the ordinary smooth function belongs to the
operator domain with its usual negative Laplacian. Now choose boxes
escaping to infinity containing normalized packets
\[
       R^{-1}\phi((x-z)/R)\ee^{\ii\xi\cdot x}
\]
in real coordinates, with fixed compactly supported smooth
$\phi$ of norm one. As $R\to\infty$ the residual at $|\xi|^2$
is $O_\xi(R^{-1})$ by differentiation. Weyl's criterion and
nonnegativity give the asserted essential spectrum.

\emph{Irrational angles.}
Rational nonintegral angles in the single family have $J\ne0$
upon reduction. Integral angles have trivial holonomy. For irrational
$\theta$ we show that in any fixed finite box all turns can be made
simultaneously as close to integers as desired by translation.
Let $D=F-12$ and choose an integer $B$ greater than its cardinality
and diameter. Start with a translation avoiding both axes for each
offset. Preserve it modulo high enough powers of all primes up to
$B$ that the small-prime part $D_d$ of each coordinate gcd is fixed.

Choose a distinct prime $\ell_d>B$ for each $d$. By density of
irrational rotations choose $t_d\ge2$ with
\[
       \operatorname{dist}\big(\theta(\tau(D_d)t_d-1),\Z\big)<\eta .
\]
Impose on both coordinates of $z+d$ the residue
$\ell_d^{t_d-1}\bmod\ell_d^{t_d}$. No other offset can share this
gcd prime, by the diameter bound. Fix a compatible vertical coordinate
avoiding all zeros. For every remaining prime dividing any of the
resulting vertical coordinates, avoid in the horizontal coordinate
the at most $|D|$ classes that would introduce this prime into a
gcd. There are only finitely many such primes and each exceeds $B$.
The Chinese remainder theorem gives the horizontal coordinate, also
avoiding the axes. The gcd at $d$ is now exactly
$D_d\ell_d^{t_d-1}$. This proves the approximation.

First choose a wide box and a unit test function of small ordinary
energy there, then cut it off near the finite holes as above. On the
remaining fixed compact support the connection can be represented
in a unitary gauge by the real potential
$\sum_{p\in F}\alpha_p\dd\arg(x-p)$ with $|\alpha_p|<\eta$,
using translated coordinates. Indeed its periods give the chosen
holonomies, which determine a flat line connection up to gauge.
The potential tends uniformly to zero on that support as $\eta\to0$.
Taking the accuracy last gives arbitrarily small Rayleigh quotients.
\end{proof}

For a small check, at $m=2$ the periodic construction gives
$p=240+399\ii$ with left and right triples both $(0,3,14)$.
For $\theta=\sqrt2-1$ the companion program also constructs a
translated three-by-three box with seven left $r$-weights equal to
$70$ and two equal to $99$. In fact, for offsets $(i,j)$ with
$0\le i,j\le2$ added after the left shift, start both coordinates
at $1$ modulo $4,9,5,7$. Assign $11,13,17,19,23,29,31,37,41$ in lexicographic order. Use $t_d=50$ when $\gcd(1+i,1+j)>1$ and $71$ otherwise.
The least nonnegative CRT representatives already have the desired
gcds, which the program verifies directly. The inequalities
$|70\sqrt2-99|<1/100$ and $|99\sqrt2-140|<1/100$ give the
claimed small turns.

Both the gapped and the gapless angle sets are dense. This conclusion
concerns the specified scalar operator on a punctured plane. It
uses neither a field-theoretic mass assumption nor a compact torus
spectrum. The marked flat bundles on a square torus in \cite{h7}
give a different spectral problem.

\section*{Reproducibility}
Run \texttt{python3 -IB anc/run.py} from the extracted source directory.
The script \texttt{opening.py} checks the Gaussian divisor norms,
the two matrix identities at zero phase and rational bounds on the
difference between the parameters. The spectral conclusions follow
from Theorem~\ref{spec}. The script \texttt{verify\_gaussian.py}
checks finite examples throughout the paper, including the nine
sites of Section~\ref{gap}. The script \texttt{ternary\_counts.py}
repeats both counts in Section~\ref{twists} in two orders of summation.
The recorded output is in \texttt{anc/verification.txt}.

\section*{Research direction, AI assistance and human review}
Rui Hao directed the research on the complex geometry of integers. He selected the norm-65 example and the comparison of two nearby parameters with different spectral bottoms for the opening of this paper. He requested the accompanying verification programs and run log.

OpenAI's ChatGPT and Codex assisted with the mathematical arguments, proof review, verification programs, computations and preparation of the manuscript. AI tools generated most of the English text.

Rui Hao has reviewed and understood parts of this work without independently checking every proof. He has authorized public posting of this version.

\smallskip
\noindent\emph{Rights notice.} HEX NOAI 1.0. No permission is granted
to use this manuscript for training or fine-tuning AI models without
the rights holder's express written consent.

\end{document}